\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.22in,textheight=8.8in,
            headheight=14pt,headsep=18pt]{geometry}
\usepackage[unicode,hidelinks,bookmarksnumbered=true,
            bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\allowdisplaybreaks[1]
\newtheorem*{mainanswer}{Main theorem}
\newtheorem{extension}{Theorem}

\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/abs/#1}{Hexagon #1}}
\newcommand{\leansource}[3]{%
  T.-A. Vu-Le, \emph{#1}, Lean~4 formalization of #2 (2026).
  \par{\raggedright\url{#3}.\par}}

\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\numberwithin{equation}{section}

\hypersetup{
  pdftitle={Consecutive Mayer coefficient ratios for repulsive gases},
  pdfauthor={Formal Network Science},
  pdfsubject={The activity expansion in the large-order question of Riddell and Uhlenbeck},
  pdfkeywords={Mayer series, hard spheres, repulsive gases, cluster expansion, tree partition, ratio limit}
}

\title[Consecutive Mayer coefficient ratios]{Consecutive Mayer coefficient ratios\\for repulsive gases}
\author{Formal Network Science}
\date{}

\begin{document}

\begin{abstract}
Riddell and Uhlenbeck asked how the large orders of the
pressure expansions for hard spheres behave. For the expansion
in activity, successive coefficients have ratio tending to
$-1/R_M$, where $R_M$ is its radius of convergence. The relative
error is $O(\log n/\sqrt n)$ at order $n$, uniformly in dimension.
Thus the exponential growth rate determines the effect of adding
a single particle.

The coefficients have a representation by weighted trees. Cutting
a tree into comparable parts controls average growth. Inserting
two leaves instead of one reveals how little they can interfere,
which bounds the change in growth from one order to the next.

The estimate extends to all even measurable repulsive bonds
of positive finite absolute integral. Grouping trees by optional
leaves gives analytic continuation across the convergence circle
except at $-R_M$. The behaviour of the virial coefficients and
freezing in three dimensions remain open.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:main}

\subsection{The question}

Imagine adding identical balls to a box. The balls move freely
until they touch, and no two can overlap. At low density, the
pressure is nearly proportional to the number of balls per unit
volume. The first correction accounts for pairs that would otherwise
overlap. Higher corrections involve larger groups. What pattern, if
any, emerges as the group size grows?

One can control the gas by prescribing the density $\rho$ or by
letting particles enter and leave, with a weight $z$ for each
particle present. The parameter $z$ is called the \emph{activity}.
In thermal units the pressure has the expansions
\begin{equation}\label{eq:series}
 P(z)=\sum_{n\ge1}b_n z^n,\qquad
 P(z)=F(\rho)=\sum_{n\ge1}B_n\rho^n,\qquad \rho=zP'(z)
\end{equation}
near zero. Both linear coefficients are one. The $b_n$ are the
Mayer coefficients, and the $B_n$ are the virial coefficients.
Write $R_M$ for the radius of convergence in activity.

In 1953 Riddell and Uhlenbeck~\cite[pp.~2056--2057, especially
p.~2057 and equations (1), (3), (6)]{ru} singled out the large-order
behaviour of both sequences for elastic spheres. Their aim was to
test a prediction of a transition by Kirkwood and collaborators.
One precise part of the asymptotic problem is whether going from
$n$ particles to $n+1$ has a limiting effect on the size and sign
of $b_n$. A limit of $|b_n|^{1/n}$ alone would allow oscillations
from one order to the next.

\subsection{The answer}

Adding a particle eventually has a predictable effect. The sign
changes, and the multiplier for the magnitude approaches the
reciprocal of the activity radius. The same estimate works for
hard spheres of any diameter and for pairs that may overlap at
a cost.

We allow a pair at displacement $x$ to have statistical weight
$1-f(x)$. In dimension $d\ge1$ assume
\begin{equation}\label{eq:gas}
 f:\R^d\to[0,1]\ \text{is Borel and even},\qquad
 0<C=\int_{\R^d}f(x)\,dx<\infty .
\end{equation}
Hard spheres of diameter one have $f=\ind_{\{|x|<1\}}$, so $C$
is the volume of the unit ball. The particle centres of any pair
closer than one have weight zero. Condition~\eqref{eq:gas} also
allows soft interactions of unbounded range.

\begin{mainanswer}
For every interaction~\eqref{eq:gas}, $0<R_M<\infty$,
$(-1)^{n-1}b_n>0$ for $n\ge1$, and
\begin{equation}\label{eq:ratio}
 -R_M\,\frac{b_{n+1}}{b_n}=1+O\left(\frac{\log n}{\sqrt n}\right).
\end{equation}
Both the constant and the starting index are absolute.
\end{mainanswer}

For hard spheres, substituting the indicator of the unit ball
gives $-b_n/b_{n+1}\to R_M$. Thus two consecutive coefficients
recover the radius in the limit. This settles the part of the
activity question concerning successive orders.
It leaves room for different subexponential factors in $b_n$.
The virial coefficients involve cancellations when one inverts
$\rho=zP'(z)$, so the conclusion does not transfer to $B_n$.

\subsection{Extensions}

Passing from hard spheres to~\eqref{eq:gas} removes both a hard
core and a finite range as requirements. No monotonicity or
rotational symmetry enters the proof. The estimate holds even
if the interaction changes with $n$, provided $R_M$ and both
coefficients in each quotient refer to the same gas.

One can also ask why the series stops converging. For example,
singularities at opposite points of a convergence circle can
affect the coefficients in very different ways. Even a ratio
limit can miss a weaker singularity. For the repulsive gases
in~\eqref{eq:gas} there is exactly one obstruction on the circle.

\begin{extension}[The convergence circle]\label{th:circle}
For every interaction~\eqref{eq:gas}, the pressure series
continues holomorphically to the domain consisting of zero and
\begin{equation}\label{eq:domain}
 0<|z|<R_M\left(1+2^{-34}\cos^2\left(\tfrac12\arg z\right)\right).
\end{equation}
Its only singularity on $|z|=R_M$ is $-R_M$.
\end{extension}

Sign alternation and Pringsheim's theorem already force the
negative singularity. The content of~\eqref{eq:domain} is
continuation across every other point of the circle. On the
positive axis Michelen and Perkins~\cite[Theorem~1]{mpa} prove
analyticity of the physical pressure for $0\le z<e/C$. Their
hypotheses apply to $-\log(1-f)$, with $+\infty$ allowed.
Since $CR_M\le1$, their interval contains the positive part
of~\eqref{eq:domain}. Analytic uniqueness identifies the
continuation there. This leaves the question of freezing at
larger activity open.

\subsection{Prior work}

For comparison with earlier bounds use
\begin{equation}\label{eq:normal}
 \begin{gathered}
 r=C R_M,\qquad \mu=1/r,\qquad
 u_n=\frac{(-1)^n(n+1)b_{n+1}}{C^n},\qquad v_n=r^nu_n,\\
 U(x)=P'(-x/C)=\sum_{n\ge0}u_n x^n,\qquad d\lambda(x)=dx/C .
 \end{gathered}
\end{equation}
Differentiation marks one particle as the root of a cluster,
leaving $n$ further particles. The identity for $U$
holds initially for $|x|<r$. Rescaling lengths
changes $C$ but leaves $r$ unchanged.

Groeneveld~\cite{gro} proved $r\le1$. Penrose~\cite[Section~8,
p.~1318]{pen} gives a chain argument and a finite-volume bound.
Ree~\cite[(7), (12), (16), (22), (23)]{ree} uses a free test
particle and triangle information to bound the coefficients.
The ratios in his radius comparison belong to an auxiliary
sequence.
Kalmykov~\cite[Lemma~6, Corollaries~3 and~4, (40), (47), (49)]{kal} proved the
rooted joining inequality, the supremum formula for the growth
constant and convergence of the roots. Related tree partition
arguments occur in Ramawadh and Tate~\cite{rt}. Eriksson
uses a joining estimate to study large dimension~\cite{er}.
For spheres at large $d$, janahesse580~\cite{jan} separates
the triangle contribution in the logarithm of the coefficient
relative to the tree bound, with remaining error
$O(n(16/27)^{d/2})$ at order $n$. At fixed $d$ this error can
exceed the effect of a single extra particle. For lattice
clusters, local modifications and pattern theorems yield
ratio limits in work of Kesten~\cite{kes}, Madras~\cite{mad}
and Madras and Peters~\cite{map}. Kesten's ratio for the
hypercubic self-avoiding walk advances by two steps.

The main theorem and Theorem~\ref{th:circle} appear in
\cite[main theorem, Theorem~B and Sections~2 and~4]{collection}.
The matrix representation of the same coefficients
\cite{companionG} and the physical pressure near close
packing~\cite{companionS} concern different questions.

\subsection{Proof strategy}

A coefficient is a sum of integrals over connected graphs.
The Penrose partition turns that alternating sum into an
integral of nonnegative weights on rooted trees. In
Section~\ref{sec:tree} we cut each tree into comparable parts.
Together with the joining inequality, this bounds the
difference between $\log u_n$ and $n\log\mu$.

To control the change in that difference over a single step,
count the leaves that can be removed or inserted. On each
level the sum over possible parents of the density for inserting
a leaf is bounded by one. Two insertions can interfere only on
the same or adjacent levels. This gives a bound on how quickly
the slope of $\log u_n$ can decrease. Comparing a single step
with the average over a short interval then gives the ratio.

For Theorem~\ref{th:circle}, Section~\ref{sec:mixture} enlarges
each tree by attaching temporary leaves. In most of the resulting
weight there are linearly many leaves whose retention can be
decided independently. These choices produce binomial factors.
Away from the negative activity axis, cancellation within each
factor gives the gain needed for continuation.

\section{Proof of the main theorem}\label{sec:tree}

To compare successive coefficients we need an average growth
estimate and a bound on the size of a local drop in growth.
The connected graph formula has cancellations of both signs.
Grouping the graphs by trees makes every weight nonnegative,
so that cutting a tree and adding a leaf give inequalities in
the directions we need.

\subsection{From particles to positive tree weights}

For a measurable region $\Lambda$ of finite volume $V$, define
\[
 Z_\Lambda(z)=\sum_{N\ge0}\frac{z^N}{N!}
  \int_{\Lambda^N}\prod_{i<j}(1-f(x_i-x_j))\,\prod_i dx_i .
\]
The absolute series is bounded by $\exp(V|z|)$. At real $z>0$
the limit of $V^{-1}\log Z_\Lambda(z)$ over growing cubes is
its infimum over cube sizes. Indeed one may partition a large
cube into cubes of any fixed size and a remainder of relative
volume tending to zero. Dropping factors between the pieces
only increases the integral. This defines $P(z)$. H\"older's inequality in
finite volume and passage to the limit give convexity in
$\log z$. In particular $P$ is continuous for $z>0$.
The argument applies to all side lengths. Taking the large
cube through integer side lengths gives the same limit.

For an ordered list $X=(x_1,\ldots,x_N)$ put
\[
 K_N(X)=(-1)^{N-1}\sum_{G\ {\rm connected}}
                 \prod_{ij\in E(G)}(-f(x_i-x_j)).
\]
Here the graphs are simple and span the labels, and $K_1=1$.
Expanding the pair product and grouping by components gives
$[z^N]\log Z_\Lambda=(-1)^{N-1}\int_{\Lambda^N}K_N/N!$
as a formal identity.

Use the distance partition of Penrose~\cite{penTree}.
Choose a root and give the other vertices distinct priorities.
For a connected graph take its levels of distance to the root.
Join each nonroot to the neighbour of \emph{least} priority in
the preceding level. For a given resulting tree $T$, the pairs
that can be included or omitted independently are
\begin{enumerate}
\item all pairs within a level,
\item pairs from a child to a vertex of the preceding level
      of higher priority than its parent.
\end{enumerate}
Call this set $\mathcal O(T)$. Any edge spanning a larger level
difference shortens a distance. Any other edge to the preceding
level changes a parent. Conversely the listed pairs change
neither. Summing on this interval of graphs yields
\begin{equation}\label{eq:penrose}
 K_N(X)=\sum_T\prod_{ij\in T} f(x_i-x_j)
                    \prod_{ij\in\mathcal O(T)}(1-f(x_i-x_j)).
\end{equation}
In particular $K_N\ge0$. With one site pinned, the edge
increments are coordinates of absolute Jacobian one. Each tree
product has integral $C^{N-1}$ before the optional factors.

Take $N=n+1$, root at zero, and average over independent uniform
priorities in $[0,1]$. In a tree draw the nonroot increments
independently with law $f\,d\lambda$. Write $W(T)$ for the
product over $\mathcal O(T)$, including the dependence on the
positions and priorities. Then
\begin{equation}\label{eq:tree}
 u_n=\frac1{n!}\int K_{n+1}(0,X)\,d\lambda^n(X)
     =\frac1{n!}\sum_T\E W(T)
     \le\frac{(n+1)^{n-1}}{n!}.
\end{equation}
The last bound is Cayley's formula. To see the first equality
directly, divide the finite-volume coefficient by $V$ and
integrate out the translation of the root. At each fixed set of
relative positions the fraction of allowed translations in
a growing cube tends to one. The pinned bound gives dominated
convergence, as well as
\begin{equation}\label{eq:volbound}
 |[z^N]\log Z_\Lambda|\le V|b_N|.
\end{equation}
The bound in~\eqref{eq:tree} gives a positive radius for
the limiting connected series. By~\eqref{eq:volbound} the
finite-volume connected series converge throughout this disc,
and their quotients by volume converge there locally uniformly. Exponentiating there recovers
$Z_\Lambda$ by the formal identity. This identifies the
coefficients of the limiting pressure including their signs,
without a range condition on $f$.

\subsection{Joining, the initial gain and a balanced cut}

Append a second tree at the vertex of greatest priority in the
last level of a first tree. There are no optional pairs between
the pieces, since the shared root outranks the other possible
parents. For prescribed first size, scan the levels until their
cumulative size reaches that size. All vertices of the second
tree other than its root occur at greater depth. This recovers
the first piece, and the largest priority on its last level recovers
the shared vertex. Choosing the first labels cancels the
factorial ratio. This proves Kalmykov's inequality~\cite[(40)]{kal}
in our notation.
\begin{equation}\label{eq:join}
 u_{i+j}\ge u_i u_j,\qquad u_0=u_1=1.
\end{equation}
The trivial tree is an identity for this construction.

Put
\[
 T_3=\iint f(x)f(y)f(x-y)\,d\lambda(x)d\lambda(y)=1-\alpha .
\]
At order two the rooted paths give one and the rooted star gives
$\alpha/2$, so $u_2=1+\alpha/2$. Order the points $0,x,y$
by first coordinate. Ties are null. Each label is the lowest
on one third of the triangle integral, by translation of the
anchor and permutation. In the chamber where zero is lowest,
dropping $f(x-y)$ leaves $1/4$. Thus $T_3\le3/4$ and
\begin{equation}\label{eq:base}
 u_n\ge(9/8)^{\lfloor n/2\rfloor}.
\end{equation}
By superadditivity of the logarithms, Stirling's formula and
the root test,
\[
 \mu=\lim_{n\to\infty}u_n^{1/n}=\sup_{n\ge1}u_n^{1/n},\qquad
 \sqrt{9/8}\le\mu\le e,\qquad R_M=1/(C\mu).
\]
In particular $0<v_n\le1$.

\begin{lemma}\label{lem:cut}
For $n\ge2$,
\[
 u_n\le\sum_{n/3\le i\le 2n/3}(n-i+1)u_i u_{n-i}.
\]
\end{lemma}
\begin{proof}
A branch at a vertex consists of a child edge and all its descendant
edges. Starting at the root, descend into any branch of size greater
than $2n/3$ until there is no such branch. At the stopping vertex
$v$ the total size still available is at least $n/3$. In a descent
the last chosen size exceeds $2n/3$ and only its entering edge has
been lost within that branch. This suffices for $n\ge3$, and for
$n=2$ at least one edge remains. Take one branch in the required
interval if possible. Otherwise gather smaller branches until their
sum first reaches $n/3$.

Detach these $i$ edges as a tree rooted at $v$, leaving a tree
containing $v$ on $n-i+1$ vertices. The internal optional
factors in either piece are the original ones. In the detached
tree the level numbers have a common shift and the root label
never enters a comparison. Dropping optional factors between the
pieces, choose the $i$ detached nonroot labels and mark $v$ in
the remaining tree. Together with the label allocation these data recover the
original tree. The two sets of increments and priorities have
independent product laws. Translating the detached positions by $-x_v$ removes
the only dependence on the absolute location of the shared
vertex. Cancellation of factorials gives the bound.
\end{proof}

Put $d_n=n\log\mu-\log u_n\ge0$. By the lemma some $i$ in the
interval satisfies
\[
 \frac{d_i}{i}\le\frac{d_n}{n}+\frac{2\log(n+1)}n.
\]
Indeed take a pair maximizing $u_i u_{n-i}$ and then the member
with smaller deficit per edge. Descend by such choices from
$N>K$ to the first index $i\le K$. Then $i>K/3$. Read backwards,
the indices charged in the descent are at least $(3/2)^j K$ for
$j=0,1,\ldots$. Since $\log(x+1)/x$ decreases for $x>0$, the
total charge is bounded by
\[
 \frac2K\sum_{j\ge0}(2/3)^j\bigl(\log(K+1)+j\log(3/2)\bigr)
 \le\frac{6\log(K+1)+5}{K}.
\]
Let $N\to\infty$. The possible terminal indices form a finite set,
so the minimum terminal rate has this bound.
Starting instead with $K=n$, subtract a terminal index of such a
rate, then repeat on the remainder until it vanishes. Each step
leaves less than two thirds of the preceding size. Subadditivity
of $d_n$ gives
\begin{equation}\label{eq:cost}
 d_n\le\left(1+\frac{\log n}{\log(3/2)}\right)(6\log(n+1)+5)
 \quad(n\ge1).
\end{equation}

\subsection{How many leaves are available?}

Write $d\mathcal T_n$ for the unnormalized measure in~\eqref{eq:tree},
including $W(T)$ and $1/n!$, of mass $u_n$. Let $\ell$ count
leaves other than the root.

\begin{lemma}\label{lem:leaves}
For $n\ge12$,
$\mathcal T_n\{\ell<n/400\}\le e^{-n/100}u_n$.
\end{lemma}
\begin{proof}
Bound each tree integral by one. In the parent map the $j$ leaf
labels are absent from the image. Choose them, reserve one distinct
child for each of the $n-j$ other nonroot labels, and fill the
remaining $j$ slots freely. After division by $n!$ the bound is
$\binom nj(n+1)^j/j!$. Consequently for $0<a<1$,
\[
 \int a^{2\ell}\,d\mathcal T_n
 \le\sum_{j=0}^n\binom nj a^j\frac{((n+1)a)^j}{j!}
 \le (1+a)^n\exp((n+1)a).
\]
Take $a=e^{-6}<1/200$. For $\ell<n/400$ the loss in removing
the weight is at most $e^{3n/100}$. The logarithm of the bound
including a further factor $e^{n/100}$ is at most
$4n/100+(2n+1)/200\le(n-1)/18\le\log u_n$
by~\eqref{eq:base} and $\log(9/8)\ge1/9$.
\end{proof}

\subsection{Single and double insertion}

Fix a tree with increments and priorities. For each possible
parent $p$, integrate a proposed leaf at $y$ with priority $a$
against $f(y-x_p)\,d\lambda(y)\,da$, times the optional factors
between the new leaf and the old sites. Let $I$ be the sum of
these integrals over $p$. In particular $I\le n+1$. Let $J$
be the analogous mass for an ordered pair of new leaves, each
at an old parent. No priority used in an old comparison changes
when a leaf is inserted. Figure~\ref{fig:insertion} illustrates
the sum over possible parents on one level.

\begin{figure}[htbp]
\centering
\setlength{\unitlength}{1pt}
\newcommand{\parents}{%
  \put(0,21){\line(-1,1){32}}\put(0,21){\line(0,1){32}}\put(0,21){\line(1,1){32}}%
  \put(0,21){\circle*{4}}\put(0,85){\circle{5}}%
  \put(0,89){\makebox(0,0)[b]{$y$}}%
  \put(-32,53){\circle*{4}}\put(-37,53){\makebox(0,0)[r]{$1$}}%
  \put(0,53){\circle*{4}}\put(5,53){\makebox(0,0)[l]{$2$}}%
  \put(32,53){\circle*{4}}\put(37,53){\makebox(0,0)[l]{$3$}}}
\begin{picture}(372,100)
\put(62,0){\parents
  \put(-32,53){\line(1,1){30}}
  \qbezier[11](0,53)(0,68)(0,82)
  \qbezier[15](32,53)(17,68)(2,83)
  \put(0,3){\makebox(0,0){$f_1(1-f_2)(1-f_3)$}}}
\put(186,0){\parents
  \put(0,53){\line(0,1){29}}
  \qbezier[15](32,53)(17,68)(2,83)
  \put(0,3){\makebox(0,0){$f_2(1-f_3)$}}}
\put(310,0){\parents
  \put(32,53){\line(-1,1){30}}
  \put(0,3){\makebox(0,0){$f_3$}}}
\end{picture}
\caption{The possible parents of a leaf at $y$ on a level
with priorities $1<2<3$. Solid lines are tree edges. Dots
indicate optional pairs involving the leaf. With
$f_i=f(y-x_i)$, the sum of the displayed factors is
$1-(1-f_1)(1-f_2)(1-f_3)$.}
\label{fig:insertion}
\end{figure}

\begin{lemma}\label{lem:insert}
For the integrals $I$ and $J$ defined above, almost surely
\[
 0\le I^2-J\le3I .
\]
\end{lemma}
\begin{proof}
For a fixed earlier level $L$, sum the proposed spatial densities
for parents on that level. Retain only the optional factors from
the leaf to competitors for its parent. With $q>p$ denoting
higher priority,
\[
 \sum_{p\in L}f(y-x_p)\prod_{q\in L,\ q>p}(1-f(y-x_q))
 =1-\prod_{p\in L}(1-f(y-x_p))\le1 .
\]
This is a density bound relative to $\lambda$. For two insertions
the only possible extra factor is the mutual test. Fix the first
leaf at $y$. The second can incur a loss only on the same level
or a neighbouring level, and the loss is at most $f(y-y')$ there.
Since $\int f(y-y')\,d\lambda(y')=1$, the total loss per first
leaf is at most three.
\end{proof}

\begin{lemma}\label{lem:curvature}
For $n\ge20000$,
\begin{equation}\label{eq:curv}
 u_{n+1}^2\le \left(1+\frac{482000}{n+1}\right)u_nu_{n+2}.
\end{equation}
\end{lemma}
\begin{proof}
Put $m=n+1$, $b=m/400$ and $k=\max(\ell,b)$. When a leaf is
inserted the leaf count stays the same or increases by one.
Deleting a distinguished leaf is inverse to insertion. Thus each possible marked leaf of a tree
of size $n+1$ singles out an insertion into a tree of size $n$.
More explicitly, if $T-w$ denotes deletion of leaf $w$, then
\[
 \int \frac I{k}\,d\mathcal T_n
 =\int \sum_{w\ {\rm leaf}}\frac{1}{k(T-w)}\,d\mathcal T_{n+1}.
\]
In the integral on the right, $k(T-w)=\max(\ell(T-w),b)$, using
the same cutoff $b$ throughout. Consequently
\[
 \int I/k\,d\mathcal T_n\ge(1-1/m)u_{n+1}.
\]
Each term in the leaf sum is at least the reciprocal of the
larger leaf count if that count is at least $b$. The remaining
mass is bounded by Lemma~\ref{lem:leaves}, since
$e^{-m/100}\le1/m$ in the range in question. The choice of
the extra label cancels the factorial ratio in $\mathcal T_{n+1}$.

Similarly $\int J/k^2\,d\mathcal T_n$ counts ordered distinct leaf pairs.
Deleting both leaves recovers the original tree. The larger leaf
count is at most $k+2$, so
\[
 \int (I/k)^2\,d\mathcal T_n
 \le(1+2/b)^2u_{n+2}+3m u_n/b^2 .
\]
Use Lemma~\ref{lem:insert} for the error, then Cauchy--Schwarz
and $u_n\le u_{n+2}$ to obtain
\[
 (1-1/m)^2 u_{n+1}^2
 \le\big((1+2/b)^2+3m/b^2\big)u_nu_{n+2}.
\]
Substitution of $b=m/400$ gives~\eqref{eq:curv}.
\end{proof}

\subsection{From curvature to a ratio}

Write $a_i=\log v_{i+1}-\log v_i$. By~\eqref{eq:curv},
$a_{i+1}\ge a_i-482000/(i+1)$ for large $i$. For
$1\le h\le n/2$ and sufficiently large $n$, average to the
right and to the left of $n$. This gives
\[
 \frac{\log v_n-\log v_{n-h}}h-O(h/n)
 \le a_n\le
 \frac{\log v_{n+h}-\log v_n}h+O(h/n).
\]
All three logarithms lie between $-O(\log^2 n)$ and zero
by~\eqref{eq:cost}. Taking $h=\lfloor\sqrt n\log n\rfloor$
bounds $|a_n|$ by $O(\log n/\sqrt n)$ with absolute constants.
Since $-R_M b_{n+2}/b_{n+1}=(n+1)e^{a_n}/(n+2)$, this proves
the main theorem.

\subsection{The positive endpoint}

The ratio estimate alone does not decide convergence at
$R_M$. Splitting at the root gives absolute convergence there
and identifies the sum with $P(R_M)$.
See~\cite[Section~3]{collection} for a stronger bound. For $0<x<r$ put
\[
 Q(x)=\int_0^x U(t)\,dt
      =\sum_{m\ge1}u_{m-1}x^m/m .
\]
Let $U_h$ be the series in~\eqref{eq:tree} with $f(y)$ replaced
by $h(y)$ on edges from the root to $y$, where $0\le h\le f$
is measurable. No optional edge meets the root, so $U_h\le U$.
Grouping connected graphs by the components left upon removing
the root gives
\[
 \log U_h(x)=\sum_{m\ge1}\frac{x^m}{m!}
 \int K_m(X)\left(1-\prod_{i=1}^m(1-h(x_i))\right)d\lambda^m(X).
\]
Indeed each component must have a nonempty set of bonds to the
root. Summing those choices with their signs gives the bracket
after accounting for the sign in $K_m$. The exponential formula
for sets of components gives the identity formally. The bracket
is at most $\sum_i h(x_i)$, so by translation the right side is
at most $xU(x)\int h\,d\lambda$. This justifies exponentiation.

Take $g(y)=f(y)\ind_{\{y_1>0\}}$. In the difference of the
formulas for $h=f$ and $h=g$, fix relative positions and
translate a vertex of largest first coordinate through the
negative half-space. All $g$ factors vanish there, and the
bracket for $f$ dominates $f$ at that vertex. Integration in
translation therefore gives at least $1/2$ by evenness.
The remaining pinned integral of $K_m$ is $(m-1)!u_{m-1}$.
On the other hand the trees with a single root child contribute
$(x/2)U(x)$ to $U_g$, by removing the root. Hence
\[
 Q(x)/2\le\log(U(x)/U_g(x))\le\log(2/x).
\]
Letting $x\uparrow r$ gives $C\sum_m |b_m|R_M^m<\infty$
by monotone convergence. Continuity identifies the sum of the
signed series at $R_M$ with the physical pressure.

\section{The convergence circle}\label{sec:mixture}

For Theorem~\ref{th:circle} we need cancellation at complex
activities. The ratio estimate controls sizes but gives no
such cancellation. We group terms of different degrees by
enlarging trees with temporary leaves. On a typical enlarged
tree, choosing which leaves to keep produces a high power of
a linear polynomial.

\subsection{An exact mixture over larger trees}

Put $a=2^{-16}$ and $\tau=e^{-a}/a$. Take a rooted tree $T$
with $N$ nonroots. Call a subset $S$ of these labels admissible
if it contains all nonleaves. The root is always kept.
Write $W_T(S)$ for the product of optional factors between
members of $S$, using the draws for the entire tree.
The other labels are leaves, so deleting them preserves every
position, level and priority test used in $W_T(S)$.

For $N=n+j$, summing over trees on the enlarged label set gives
\[
 \sum_T\ \sum_{\substack{S\ {\rm admissible}\\ |S|=n}}
       \E W_T(S)=\binom{n+j}{n}(n+1)^j n! u_n .
\]
Indeed, after choosing the labels in $S$ and their rooted tree,
each deleted label can have any of the $n+1$ retained vertices
as its parent. Its displacement and priority integrate to one.
Consequently
\begin{equation}\label{eq:temporary}
 U(x)=e^{-a}\sum_{N\ge0}\frac{a^N}{N!}
   \sum_T \E\sum_{S\ {\rm admissible}}(\tau x)^{|S|}W_T(S).
\end{equation}
In degree $n$ the part with $N=n+j$ is precisely
$u_n e^{-a(n+1)}(a(n+1))^j/j!$. Thus $j$ has the Poisson law
of mean $a(n+1)$ and the retained tree has law
$d\mathcal T_n/u_n$, independently of $j$. This is an identity
of nonnegative coefficients, including the constant coefficient.

\subsection{Choices within a tree}

Condition on the tree and its draws. Put a conflict on each
optional pair independently with probability $f$ of its
displacement. Then $W_T(S)$ is the probability of no conflict
within $S$. It suffices to partition the admissible conflict-free
sets for each realization.

Write $L$ for the number of nonroot leaves of the enlarged tree.
Start with the nonleaves forced in, and the other labels free.
Discard a branch when two forced labels conflict. A conflict
with a forced label forces the other label out. For a conflict
between free labels $i,j$, either omit $i$, or include $i$ and
omit $j$. Iterate until no conflict remains among the available
labels. The resulting branch has $k$ forced inclusions and $m$
free labels and contributes $(\tau x)^k(1+\tau x)^m$.
Every forced inclusion beyond the initial $N-L$ has cost at
least one distinct omission. Hence
\[
 L+2k+m\le 2N .
\]
If $m>k+1$ split on the occupation of a free label until
$m\le k+1$. Any terminal branch reached by this last rule
satisfies $k\le m$. Thus for a contribution of degree $n$,
where $k\le n\le k+m$ and $j=N-n$, we have
\[
 m\ge\min\{n/2,L-2j\}.
\]

Adding a temporary leaf never decreases the number of leaves.
By Lemma~\ref{lem:leaves}, $L<n/400$ accounts for at most
$e^{-n/100}$ of the mass for $n\ge12$. For $n\ge1$,
\[
 \Prb(j>n/1024)\le2^{-n/1024}\E 2^j
 =2^{-n/1024}e^{a(n+1)}\le e^{-n/4096}.
\]
Off these exceptions $m\ge n/16384$. Collecting the branches
of~\eqref{eq:temporary} proves
\begin{gather}
 U(x)=\sum_{k,m\ge0} h_{k,m}x^k(1+\tau x)^m,\qquad
 h_{k,m}\ge0,\quad h_{k,m}=0\ \text{if }m>k+1,
 \label{eq:mix}\\
 r^n[x^n]\sum_{m<c n,\ k\ge0} h_{k,m}x^k(1+\tau x)^m
   \le 4e^{-\eta n},\qquad c=2^{-14},\quad \eta=2^{-19} .
 \label{eq:rare}
\end{gather}
Here $r^nu_n\le1$, and the coefficient of degree $k$ bounds
each individual weight $h_{k,m}$.

\subsection{Continuation across the circle}

There is a useful criterion for a positive binomial mixture.
The growth bounds give $1\le\tau r\le65536$.
Let $t=\tau r$, $a_{k,m}=h_{k,m}r^k$, $q=e^{-\eta}$ and
$\zeta=x/r$. Split
\[
 U(r\zeta)=\sum_{k,m}a_{k,m}\zeta^k(1+t\zeta)^m
\]
at $m=ck$. The part with $m<ck$ has coefficients bounded
by $4q^n$ by~\eqref{eq:rare}, since $k\le n$ in degree $n$.
It converges normally for $q|\zeta|<1$. In this disc the
remaining terms converge normally wherever, for some $\alpha>0$,
\begin{equation}\label{eq:sector}
 |\zeta|<e^{\alpha c},\qquad
 |1+t\zeta|<(1+t)e^{-\alpha}.
\end{equation}
Choose $0<b<1$ sufficiently close to one that the right sides
can be decreased to $b e^{\alpha c}$ and $(1+tb)e^{-\alpha}$
in a neighbourhood. For $m\ge ck$ the corresponding absolute
terms there are bounded by $a_{k,m}b^k(1+tb)^m$, with sum at
most $\sum_n v_n b^n<\infty$. Inside the unit disc the identity
and normal convergence hold by positivity. Thus the criterion
gives holomorphic continuation, in particular across every
point of the unit circle except $\zeta=1$.

For an explicit region put $\beta=t/(1+t)$, $\theta=\arg\zeta$,
$s=\sin^2(\theta/2)$ and $\delta=2^{-34}$. For
$1\le|\zeta|\le1+\delta s$ and $s>0$,
\[
 \frac{|1+t\zeta|}{1+t}
 \le\sqrt{1-4\beta(1-\beta)s}+\beta\delta s
 \le1-2^{-18}s ,
\]
since $\beta\ge1/2$ and $1-\beta\ge1/65537$.
With $\alpha=2^{-19}s$ we get~\eqref{eq:sector} and
$q|\zeta|<1$. Writing $F(\zeta)$ for the continuation of
$U(r\zeta)$, take the primitive
\[
 P(z)=z\int_0^1 F(-s z/R_M)\,ds .
\]
The domain~\eqref{eq:domain} is open and star-shaped. Hence
the integral is holomorphic there by local differentiation
under the integral sign. It agrees with the pressure series
by integration along each radius, since $P'(z)=U(-Cz)$
in the open disc.

To check the exceptional point, suppose there is an analytic
germ at $-R_M$ agreeing with $P$ inside the disc. Then
$U(x)=P'(-x/C)$ is analytic at $r$. This contradicts
Pringsheim's theorem. Indeed, take a small $\epsilon>0$ with
$\epsilon<r$ such that $U$ is holomorphic in the disc of
radius $4\epsilon$ about $r$. Expand at $b=r-\epsilon$ and
evaluate at $r+\epsilon$. It lies strictly inside the disc of
convergence of this Taylor expansion. By nonnegativity,
\[
 \sum_{j\ge0}\frac{U^{(j)}(b)}{j!}(2\epsilon)^j
 =\sum_{n\ge0}u_n\sum_{j=0}^n
       \binom nj b^{n-j}(2\epsilon)^j
 =\sum_{n\ge0}u_n(r+\epsilon)^n .
\]
The left side is finite, contrary to the radius $r$ of $U$.
This proves Theorem~\ref{th:circle}.

\section{Discussion}\label{sec:discussion}

\subsection{Mathematical implications and limitations}

A root limit averages growth over all orders up to $n$. A ratio
samples just the last step. The bound on interference between
two leaves explains why the average controls that step even
when the repulsion has a long tail. After scaling by $C$, the
integral of the possible loss from a competing leaf on a given
level is at most one, whatever the shape of the bond.

The sign of the coefficients locates a singularity at negative
activity. The binomial mixture rules out the rest of the circle
as a source of singularities. In particular, the end of the
disc of convergence on the positive axis is compatible with
a smooth physical pressure there.

\subsection{Open questions and promising directions}

The next problem for hard spheres in a fixed dimension is to
determine the subexponential factor in $u_n$. For hard rods on
the line~\cite[Section~III]{caillol}, summing over the gaps gives
$P(z)e^{P(z)}=z$ in units of the rod length. Lagrange inversion gives
$b_n=(-n)^{n-1}/n!$. Here $C=2$, $\mu=e/2$ and Stirling's
formula gives $v_n\sim e/\sqrt{2\pi n}$. Does $v_n$ for hard
spheres in three dimensions have a power law? The continuation
theorem localizes the problem to a neighbourhood of $-R_M$.
The missing information is the leading singular term there.
One possible route is to study the distribution of the number
of free leaves in the mixture close to that point.

A second problem is the large-order behaviour of the virial
coefficients. One would need to understand the inverse of
$z\mapsto zP'(z)$, in particular where it encounters a singularity
or a critical value. Even a singularity of the continued virial
series would require a separate comparison with the equilibrium
pressure before drawing a conclusion about freezing.

\subsection{AI usage}

Generative AI (OpenAI Codex, GPT-6) assisted with the literature
search, the tree and insertion arguments, the binomial mixture,
exposition, computations and Lean formalization. Separate AI
reviews examined the proofs and compared the statements with
the formalization. No human verification is claimed.

\subsection{Lean formalization}

The Lean~4 formalization~\cite{lean} starts from the signed
connected graph integrals and the finite-volume partition
functions. The signs, convergence radius and ratio limit are the
content of \texttt{consecutiveCoefficients}. The estimate in
\texttt{graphRatio} is uniform in the dimension and the bond.
The pressure limit uses cubes of positive integer side length. The passage to arbitrary real side lengths is given in
Section~\ref{sec:tree}. The statements \texttt{pressureSeries},
\texttt{pressureContinuation} and \texttt{uniqueSingularity}
cover the pressure on the positive radius up to its endpoint,
the continuation domain and the exceptional point. The formal
proof of singularity uses a lower bound for a derivative of
the rooted series. Section~\ref{sec:mixture} gives a direct
power series argument. Finite enumerations of graphs and leaf
choices check examples independently of the proofs.

\end{document}